\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}\newcommand{\F}{\mathbb F}
\newcommand{\E}{\mathbb E}
\newcommand{\Tor}{\operatorname{Tor}}\newcommand{\per}{\operatorname{per}}
\newcommand{\GL}{\operatorname{GL}}
\newcommand{\vol}{\operatorname{vol}}\newcommand{\Ind}{\operatorname{Ind}}
\title[Positive torsion growth in characteristic covers]{Positive first-homology torsion growth in characteristic towers of closed hyperbolic three-manifolds}
\author{Sihan Chen}
\date{28 November 2026}
\begin{document}
\begin{abstract}
We construct profinitely cofinal towers of finite covers in which ordinary
integral first-homology torsion grows exponentially. For each $k\ge5$ a
closed hyperbolic three-manifold admits such a tower fully invariant in
its fundamental group, with normalized lower rate
$\frac12\log((k-1)^{k-1}/(2k^{k-2}))$. We obtain the same lower bound
over closed hyperbolic rational homology three-spheres. For these
bases the cut class lives in a double cover, and mod-two abelianization
gives full invariance in the original group. An estimate on the
relative Fox differential yields the lower bound. We also obtain
regular towers with a positive rate over the alternating
$n$-component cyclic chain-link exterior for $n\ge4$. For the first
closed family we compute the leading $L^2$-Alexander coefficient of
the cut class and bound the normalized Mahler measure of the
corresponding finite-cover initial faces.
\end{abstract}
\maketitle

{\small\noindent
Owing to time constraints, the search for overlapping results was
limited, and readers who find substantial overlap with their own
published work are kindly asked to contact the author.\par
\noindent\href{mailto:3565586261@qq.com}{\nolinkurl{3565586261@qq.com}}.\par}

\section{Main results}

For a connected finite cover $Y\to X$ let
\[
 T(Y)=|\Tor H_1(Y;\Z)|,\qquad q_X(Y)=\frac{\log T(Y)}{[Y:X]}.
\]
All coefficients in this definition are trivial. Let a tower be
\emph{profinally cofinal} if its subgroups are eventually contained in
every finite-index subgroup of the fundamental group of the original
base. A fully invariant subgroup is preserved by every endomorphism, in
the sense of inclusion. In particular, it is characteristic and normal.

\begin{theorem}\label{th:main}
For every $k\ge5$ there exist a closed connected orientable hyperbolic
three-manifold $X_k$ and a nested profinitely cofinal tower of connected
covers $Y_i\to X_k$ with strictly increasing degrees, fully invariant
in $\pi_1X_k$, such that
\begin{equation}\label{eq:main}
 \liminf_{i\to\infty}q_{X_k}(Y_i)\ \ge\ c_k,
 \qquad c_k=\tfrac12\log\!\left(\frac{(k-1)^{k-1}}{2k^{k-2}}\right)>0 .
\end{equation}
A subsequence has a positive limit. Every fixed connected finite cover
$V\to X_k$ has a profinitely cofinal tower regular over $V$ with lower
limit at least $[V:X_k]c_k$ in the normalization $q_V$.
\end{theorem}

\begin{theorem}\label{th:qhs}
For each $k\ge5$ there is a closed connected orientable hyperbolic
rational homology three-sphere $M_k$ with a nested profinitely cofinal
tower of connected finite covers $M_{k,i}$, fully invariant in
$\pi_1M_k$, of strictly increasing degrees, such that
\[
 \liminf_i q_{M_k}(M_{k,i})
   \ \ge\ c_k>0 .
\]
The bases can have arbitrarily large hyperbolic volume. All levels of
the tower factor through a connected double cover whose fundamental
group maps onto the free group of rank $k-1$.
\end{theorem}

\subsection{Relation to torsion growth conjectures}

The explicit constant satisfies $c_5=\tfrac12\log(128/125)>0$.
For real $x>1$, the derivative of $2c_x$ is $\log(1-1/x)+2/x$.
The inequality $\log(1-u)>-u/(1-u)$ for $0<u<1$ makes this
derivative positive for $x\ge2$. Also
$c_k=\tfrac12\log(k/(2e))+o(1)$, since
$(1-1/k)^{k-1}\to e^{-1}$.

Lackenby asked for a finitely presented group with a nested chain of
finite-index normal subgroups of trivial intersection along which
normalized first integral homology torsion has a positive limit
\cite[Problem 51 in the published version]{AGN}. See also the
discussion in \cite[Section 1]{ABFG}. Both theorems above
give closed hyperbolic examples. The limit can be obtained by taking a
subsequence, since L\^e's upper bound gives
\[
 \limsup_i q_X(Y_i)\le\frac{\vol(X)}{6\pi}
\]
for residual normal towers over a closed hyperbolic base
\cite[Theorem 1.2]{Le}. The stronger conjecture in the closed
hyperbolic case predicts equality as a limit for every cofinal
regular tower \cite[Conjecture 5.3]{LS}. For arithmetic congruence
towers see Bergeron and Venkatesh \cite{BV} and the criterion of
Bergeron, \c{S}eng\"un and Venkatesh \cite{BSV}. The present results
establish a positive rate for specific towers. In higher real rank,
the setting of a different question in \cite{AGN}, Slutsky proves
vanishing for normalized first-homology torsion along
Benjamini--Schramm convergent sequences \cite{Slutsky}.

Liu constructs an exhausting nested tower with positive first
homology torsion growth over each closed hyperbolic three-manifold
\cite{Liu}\cite[Theorem 5.5]{LS}. Those covers can be irregular over
the base. Liu also proves that a single regular finite cover can have
positive logarithmic Alexander Mahler measure
\cite[Corollary 1.3]{LiuSR}. A single such cover gives a positive rate
in its abelian refinements. A residual tower obtained by diagonal
refinement requires a positive lower bound on the degree-normalized
Mahler measure at arbitrarily deep intermediate covers.

Baik et al.\ prove exponential torsion growth in cyclic covers of
random three-manifolds of positive first Betti number \cite{Baik}.
Alexandrov constructs closed hyperbolic examples with exponential
growth in a family of cyclic covers \cite[Sections 3--4]{Alex}.
All covers pulled back from the same integral character retain its
kernel. Champanerkar and Kofman \cite{CK} treat abelian link towers.
In a different direction, Guo constructs a vanishing-torsion tower
over a cusped manifold in response to \cite[Problem 3.6]{K3}.
Each bonding map in that tower is regular, while regularity of the
composite covers over the original base is not asserted
\cite[Remark 4.2]{Guo}.

\subsection{Proof overview}

Sections~\ref{sec:cob} and \ref{sec:glue} construct a closed
hyperbolic base $X_k$ by identifying the ends of a cobordism with a
single relative one-handle and two-handle. The relative Fox
differential is $1+u_1+\cdots+u_{k-1}$, where the $u_j$ freely generate
a retract of $\pi_1X_k$. On the finite covers in Section~\ref{sec:phases},
restriction to the free subgroup turns character averaging into
integration over independent edge phases. A matching-count estimate
bounds the logarithmic determinant in proportion to the degree.

Section~\ref{sec:alex} identifies this determinant with an initial
face of the Alexander polynomial. Section~\ref{sec:tower} controls
the loss of ordinary integral torsion in the passage from the Alexander
module to abelian covers and constructs the tower. For the rational
homology spheres, Section~\ref{sec:qhs} performs the cut in a double
cover. Its two cobordism differentials each contribute to the estimate.
A common mod-two characteristic subgroup makes both retractions
available on subgroups that are fully invariant in the original group.

Section~\ref{sec:triangle} gives a criterion involving only three
terms in an exposed Fox face. Section~\ref{sec:links} applies the
criterion to the alternating cyclic chain links of Duan
\cite[Example 6.7]{DuanU}. Section~\ref{sec:coefficient} compares
the initial-face bound with the leading $L^2$-Alexander coefficient
on $X_k$. In Section~\ref{sec:primes} a single closed fibered base
admits regular towers whose normalized primary torsion can be made
negligible at any prescribed finite set of primes at each level.

\section{A relative handle presentation}\label{sec:cob}

We compose paths in the order in which they are traversed. Take a planar
graph with vertices $P,Q$ joined by $k+1$ parallel edges
$e_0,e_1,\ldots,e_k$, all oriented from $Q$ to $P$. At the two vertices
the planar cyclic orders of the numbered edges are opposite. Its closed
regular neighborhood $L$ in the sphere is a sphere with $k+1$ holes.
Put $a_j=e_0^{-1}e_j$ based at $P$ and $a_0=1$. The $a_1,\ldots,a_k$
freely generate $\pi_1 L$. Let $S$ be the oriented double of $L$ and
write $L'$ for the second half, identified with $L$ by reflection. The
surface $S$ has genus $k$.

On the top of $S\times[0,1]$ attach an orientable three-dimensional
one-handle, using small discs about $P,Q$ in the interior of $L$. Let
$b$ be a core path from $P$ to $Q$, and put $x=be_0$. On the new top
surface truncate each of the disjoint edge interiors $e_1,\ldots,e_k$
at the attaching discs. In the tube join the arrival end of $e_j$ to
the departure end of $e_{j+1}$, with the index taken cyclically in
$1,\ldots,k$. These joining arcs can be chosen disjoint. Indeed, the
two boundary circles of the tube, parametrized with the same annular
coordinate, read the cyclic orders of the incident planar half-edges in
opposite surface orientations. Parametrize the tube as
$[0,1]\times(\mathbb R/k\Z)$, placing the end of $e_j$ at angle $j-1$
on each boundary circle. The curves $t\mapsto(t,j-1+t)$ are disjoint
and realize exactly the required cyclic shift. Their union with the
truncated edges is one simple closed curve $\gamma$. All its traversals
of the tube run from $P$ to $Q$. In the three-dimensional one-handle
each is homotopic through its attaching discs to $b$. With an appropriate
choice of initial point its word is
\begin{equation}\label{eq:rel}
 w=(xa_1)(xa_2)\cdots(xa_k).
\end{equation}
The belt meridian has algebraic intersection number $\pm k$ with
$\gamma$, so $\gamma$ is nonseparating. Attach a two-handle along it.
The resulting oriented manifold $W$ has two closed boundary components
$S_-,S_+$, each of genus $k$. Here $S_-=S\times\{0\}$. Relative to
$S_-$ we used just one one-handle and one two-handle. Put
\begin{equation}\label{eq:B}
 u_0=1,\qquad u_j=(xa_1)\cdots(xa_j)\quad(1\le j<k),
 \qquad B=\sum_{j=0}^{k-1}u_j\in\Z[\pi_1W].
\end{equation}
The boundary of the relative two-cell in the lifted handle complex is
multiplication by $B$. Each passage along the positive $x$-cell has
coefficient its initial prefix, or equivalently $B=\partial w/\partial x$
in relative Fox calculus. The other pieces of the attaching word are in
the old surface. These bases fix all lift choices up to signed group
elements.

\begin{lemma}\label{le:W}
The manifold $W$ is irreducible, has incompressible boundary, contains
no incompressible torus and is not an interval bundle.
\end{lemma}
\begin{proof}
The handles were attached in the half corresponding to $L$. Thus $W$
is the union of $L'\times[0,1]$ and a manifold $W_0$ formed from
$L\times[0,1]$ using those same two handles. They meet in the $k+1$
annuli $\partial L\times[0,1]$. Before attachment of the two-handle
the modified $L\times[0,1]$ is a handlebody. A band transverse to the
interior of $e_k$ has a properly embedded cocore arc in $L$. The product
of this arc with $[0,1]$ is a meridian disc of the handlebody. Its boundary
meets $\gamma$ once, on the truncated $e_k$, and misses the new feet.
Compression along the geometrically primitive attaching curve cancels a
handle. Thus $W_0$ is a handlebody of genus $k$. In its free group one
can eliminate $a_k$ using \eqref{eq:rel}, leaving the free basis
$x,a_1,\ldots,a_{k-1}$.

Write $v_j=[a_j]$, $v_x=[x]$ in the abelianization of this group. We
have $v_0=0$ and $v_k=-kv_x-\sum_{j=1}^{k-1}v_j$. The boundary
circle between two consecutive edges is represented up to orientation
and conjugation by $a_j^{-1}a_{j+1}$ (indices cyclic in $0,\ldots,k$).
Its homology class up to sign is $v_{j+1}-v_j$. In the displayed basis
these $k+1$ vectors are nonzero, primitive and pairwise nonproportional.
For the last two this follows from their $v_x$ coordinates and their
different $v_{k-1}$ coefficients. For the others it follows from their
distinct supports. Consequently no core is a proper power, and no two
cores have conjugate nontrivial powers. They generate a malnormal family
of maximal cyclic subgroups in the free group of $W_0$. The same is true
of the distinct peripheral subgroups of $\pi_1L'$.

In particular the gluing annuli are incompressible in both handlebodies.
Gluing irreducible pieces along incompressible annuli gives an irreducible
manifold by the innermost-circle argument. Its graph of groups has these
two free vertex groups and the $k+1$ annular edge groups. Malnormality
on both sides implies that the pointwise stabilizer of a segment of two
edges in its Bass--Serre tree is trivial. A subgroup $\Z^2$ cannot fix a
vertex in a free vertex group. If it acts on an axis, the kernel of its
action there fixes a two-edge segment and the image of a torsion-free
abelian group acting by translations is cyclic. These alternatives
exhaust the actions of a finitely generated abelian group on a simplicial
tree without inversion \cite{Serre}. Thus $\pi_1W$ contains no $\Z^2$.

Choose a prime $p$ not dividing $k$. With constant $\F_p$ coefficients
the relative handle differential is $k$, so $H_*(W,S_-;\F_p)=0$.
Poincar\'e--Lefschetz duality gives $H_*(W,S_+;\F_p)=0$ as well. Each
boundary inclusion induces an isomorphism on $H_1$ and a surjection on
$H_2$ with these coefficients, also in group homology by naturality of
the surjection from space to group homology in degree two. Stallings's
mod-$p$ central series theorem \cite{Stallings} identifies all successive
lower mod-$p$ central quotients of the surface group with those of
$\pi_1W$. A closed orientable surface group is residually a finite
$p$-group \cite{Paris}, so each boundary inclusion is injective on
fundamental groups. Finally $H_1(W,S_-;\Z)=\Z/k\Z$. A connected interval
bundle with these two closed boundary components would be the product
of one of the surfaces with an interval and its relative homology would
vanish.
\end{proof}

\begin{lemma}\label{le:epi}
Let $F$ be free on $z_1,\ldots,z_{k-1}$. There is an epimorphism
$r_W:\pi_1W\to F$ taking $u_j$ to $z_j$. Its restrictions to the two
boundary surface groups are epimorphisms.
\end{lemma}
\begin{proof}
Put $z_0=z_k=1$. On $\pi_1S$ first fold the double onto $L$, then send
$a_j$ to $z_{j-1}^{-1}z_j$. Send the new generator $x$ to $1$. Relation
\eqref{eq:rel} telescopes to $1$ and the prefix $u_j$ maps to $z_j$.
Both boundaries contain a copy of $L'$ in the untouched product
$L'\times[0,1]$. The image of either copy is already all of $F$.
\end{proof}

\section{Closing the manifold and retaining the retraction}\label{sec:glue}

\subsection{Annular slopes and gluing}

\begin{lemma}\label{le:annular-slopes}
On either end $S_\pm$ of $W$, there is an essential curve with zero
geometric intersection with every boundary slope of an essential
annulus. This includes annuli with both ends on the same surface.
Suppose copies of $W$ are glued in pairs along their incompressible
boundary surfaces. If the two sets of annular slopes are disjoint
under each gluing, the resulting closed manifold is atoroidal.
\end{lemma}

\begin{proof}
Use the characteristic submanifold of the irreducible,
boundary-incompressible $W$ \cite{JS,Joh}. Every essential annulus
is carried by its characteristic pair, with boundary homotoped in
$\partial W$. The part of the pair on an end consists of horizontal
surfaces of interval bundles and boundary annuli. If a horizontal
surface is an entire closed end, its bundle component has empty
frontier and hence is all of $W$. This is excluded by
Lemma~\ref{le:W}. If the pair meets an end in a nonempty proper
subsurface, its frontier curves there are essential by the
incompressibility of the frontier annuli. Choose one such curve.
Every annular slope is carried by the subsurface, so has zero
intersection with this curve. If there are no slopes, any essential
curve suffices. In particular, each nonempty slope set has diameter
at most two in the curve graph.

For the last assertion, let $T$ be an incompressible torus and isotope
it to minimize intersections with all the gluing surfaces. The
innermost disk argument, using incompressibility and irreducibility
of the glued manifold, makes every intersection essential in both
surfaces. A component of the cut torus is therefore an incompressible
annulus. If such a component is boundary-parallel, its parallelism
gives a product solid torus between the component and an annulus of
the cut boundary. Any further pieces of the cut torus in this region
have longitudinal boundary on the latter annulus. Incompressible
annuli of this kind in a solid torus are boundary-parallel, as is
seen by cutting along a meridian disc. Choose a parallelism
containing no further piece. Pushing across it removes two
intersections. Thus the annuli in minimal position are essential.
Each intersection circle would then give a common slope across its
gluing surface. If there are no intersections, $T$ lies in a copy of
$W$, whose fundamental group has no $\Z^2$ by Lemma~\ref{le:W}.
\end{proof}

\subsection{A gluing compatible with the free quotient}

\begin{lemma}\label{le:glue}
There is a gluing of $S_-$ to $S_+$ for which the closed orientable
manifold $X$ is hyperbolic and $r_W$ extends to $r:\pi_1X\to F$.
In particular, $A=\langle u_1,\ldots,u_{k-1}\rangle$ is a free group
on the displayed generators and a retract of $G=\pi_1X$.
\end{lemma}
\begin{proof}
Give the incoming and outgoing surfaces their cobordism orientations.
By strong equivalence of surface-group epimorphisms
\cite[Theorem 3.15]{MM}, each epimorphism in Lemma~\ref{le:epi} is
modeled by a genus-$k$ handlebody projection followed by the
projection of $F_k$ onto the marked $F_{k-1}$. The marking can
have either orientation. In the model handlebody $L\times[-1,1]$,
reflection in $L\times\{0\}$ reverses the boundary orientation and
acts trivially on the fundamental group. Composing one marking with
this reflection changes the orientation without changing the
epimorphism. Thus there is a gluing $h_0:S_-\to S_+$ preserving the
cobordism orientations and matching the epimorphisms up to
conjugation in $F$. There is a pseudo-Anosov $\beta$ on $S_+$ preserving
this marked epimorphism up to conjugation. To see this, take a meridian
$d$ of the standard handlebody and a pseudo-Anosov $f$ extending over
that handlebody \cite{Hensel}. For large $a$, $d$ and $f^a d$ have
curve graph distance at least three \cite{MasMin}, so together they fill
the surface. Penner's construction \cite{Penner} makes
$T_d T_{f^a d}^{-1}$ pseudo-Anosov. Both disc twists act trivially in
the outer automorphism group of the handlebody fundamental group
\cite{Hensel}. Transfer this mapping class by the marking of $S_+$.

Write $E_\pm$ for the annular slopes on $S_\pm$. By
Lemma~\ref{le:annular-slopes} the two sets have bounded diameter.
For $h=\beta^m h_0$ the sets $h(E_-)$ and $E_+$ are disjoint for
all sufficiently large $m$, since a pseudo-Anosov acts loxodromically
on the curve graph \cite{MasMin}. Glue by such an $h$. The identified
surface is incompressible and the resulting $X$ irreducible by gluing
along incompressible boundary. Lemma~\ref{le:annular-slopes} also
gives atoroidality.

The epimorphisms still match, so the HNN presentation extends $r_W$
to $r$ by sending the stable letter to the conjugator in $F$. The map
$z_j\mapsto u_j$ splits $r$. The glued surface is a nonseparating
incompressible surface of genus $k$. In a Seifert fibered manifold such
a surface would be horizontal, since vertical closed surfaces have Euler
characteristic zero. Cutting a Seifert fibration along a horizontal
surface leaves an interval bundle, contrary to Lemma~\ref{le:W}.
Hyperbolization for closed atoroidal Haken manifolds \cite{Otal} now
gives a hyperbolic metric on $X$.
\end{proof}

\section{Free-group characters and a determinant estimate}\label{sec:phases}

Write $\T=\{z\in\C:|z|=1\}$ and give all compact tori probability
Haar measure. For a nonzero Laurent polynomial $P$ on a torus let
$m(P)=\int\log|P|$ be its logarithmic Mahler measure. The logarithm is
integrable, also when $P$ has zeros on the torus. The following graph
estimate was used in the one-relator construction of \cite{OneRelator}.
We give its proof and then pass from edge phases to characters of
finite-index subgroups of the three-manifold group.

\begin{lemma}\label{le:per}
Let $H=(h_{ab})$ be a square $s$-by-$s$ nonnegative integer matrix with
positive permanent. Replace each entry by a sum of $h_{ab}$ independent
uniform circle variables, distinct for all labelled occurrences. Let $P$
be the determinant of the resulting matrix. Then
\[
 m(P)\ge\tfrac12\log\per H-\tfrac{s}{2}\log2.
\]
If every row and column sum of $H$ is $k\ge2$, then $m(P)\ge s c_k$,
where $c_k$ is given by \eqref{eq:main}.
\end{lemma}
\begin{proof}
The logarithmic Khintchine inequality for independent Steinhaus variables
$Z_j$ and complex coefficients $b_j$, not all zero, is
\begin{equation}\label{eq:K}
 \mathbb E\log\left|\sum b_j Z_j\right|
 \ge \tfrac12\log\sum |b_j|^2-\tfrac12\log2 .
\end{equation}
For the precise input, the sharp negative-moment inequality of Rapaport,
Tkocz and Wu \cite[Theorem 1]{RTW} bounds the moment of order $p\in(-1,0)$
of a normalized sum by the corresponding moment of $(Z_1+Z_2)/\sqrt2$.
Divide the logarithm of that inequality by the negative number $p$ and
let $p\uparrow0$. This gives \eqref{eq:K}. The limit is justified by
finiteness of a fixed negative moment and boundedness of the sum.
Jensen's formula gives $\E\log|(Z_1+Z_2)/\sqrt2|=-\tfrac12\log2$.
The published positive-moment argument of K\"onig \cite{Konig} and
its correction are discussed in \cite[Section 3]{RTW}.

Expand the determinant on its first row. Conditional on the other rows,
the coefficient of each independent edge phase is the signed complementary
minor $P_e$, repeated for parallel edges. A minor with a supported perfect
matching is a nonzero polynomial, because distinct labelled matchings give
distinct monomials. Omit the other minors. Applying \eqref{eq:K} and then
Jensen's inequality to the convex function $(v_j)\mapsto\log\sum e^{v_j}$
on the remaining variables gives
\[
 e^{2m(P)}\ \ge\ \tfrac12\sum_e e^{2m(P_e)}.
\]
Integrability of the nonzero minors justifies the inequalities. The empty
minor has determinant one. Induction and expansion of the permanent now
give $e^{2m(P)}\ge2^{-s}\per H$. For constant row and column sums Schrijver's theorem for
nonnegative integral matrices, allowing parallel edges \cite{Schrijver},
gives $\per H\ge ((k-1)^{k-1}/k^{k-2})^s$. This yields $s c_k$.
\end{proof}

\begin{proposition}\label{pr:ind}
Suppose $G$ is a finitely generated group with a retraction onto the
subgroup $A$ freely generated by $u_1,\ldots,u_{k-1}$. Let $D\le G$
be fully invariant of finite index $N$. Put
$\Gamma=D_{\mathrm{ab}}/\Tor D_{\mathrm{ab}}$ and
$\widehat\Gamma=\operatorname{Hom}(\Gamma,\T)$. For
$\chi\in\widehat\Gamma$ inflate $\chi$ to $D$ and set
$\rho_\chi=\Ind_D^G\chi$. With $u_0=1$ and $B=\sum_{j=0}^{k-1}u_j$,
\begin{equation}\label{eq:boundB}
 \int_{\widehat\Gamma}\log|\det\rho_\chi(B)|\,d\chi\ \ge\ N c_k .
\end{equation}
The determinant is a nonzero Laurent polynomial in $\chi$ after choosing
coset representatives and an integral basis of $\Gamma$. The same
conclusion holds for any finite-index normal $D\lhd G$ if the inclusion
$D\cap A\hookrightarrow D$ has a retraction.
\end{proposition}
\begin{proof}
Let $E=D\cap A$, of index $s$ in $A$. Under the first hypothesis
the retraction is an endomorphism of $G$ after inclusion of $A$.
Full invariance of $D$ gives a retraction $D\to E$. Under the second
hypothesis use the given retraction $D\to E$. The free group $E$ has torsion-free
abelianization, which embeds as a direct summand of $\Gamma$. Restriction
from $\widehat\Gamma$ onto $\widehat{E_{\rm ab}}$ is thus a surjective
continuous homomorphism sending Haar measure to Haar measure.

Upon restriction to $A$ the induced representation splits according to the
$A$-orbits on the cosets of $D$. Normality of $D$ identifies every
stabilizer in $A$ with $E$. There are $N/s$ blocks, each isomorphic to
$\Ind_E^A\xi$ with $\xi(e)=\chi(g e g^{-1})$ for a suitable coset
representative $g$. Conjugation by $g$ preserves $D$ and its free
abelianization, so each $\xi$ is individually Haar on
$\widehat{E_{\rm ab}}$. Dependence between different blocks does not
affect the integral of the sum of their logarithms.

Identify $E$ with the fundamental group of the $s$-vertex covering graph
of the rose marked by $u_1,\ldots,u_{k-1}$. Assign an independent Haar
phase to each lifted oriented generator edge and use its inverse for
backtracking. Products around closed paths define a character of $E$.
This produces Haar measure on $\widehat{E_{\rm ab}}$. Indeed, after
choosing a spanning tree, all its phases can be set to one by vertex
gauges and the remaining fundamental cycles can be assigned arbitrarily.
This gives a surjective homomorphism of tori. Such vertex gauges act by
diagonal conjugation on all generator matrices, and the edge-weighted
permutation matrices are exactly the induced representation for the
character of the loops, up to these gauges.

In these bases the block for $B$ is the identity plus the $k-1$ weighted
permutation matrices. Multiply each row by an additional independent
uniform phase. The absolute determinant is unchanged. In a given row
its $k$ labelled entries now have phases
$(U,UZ_1,\ldots,UZ_{k-1})$. These are independent Haar phases, since
this is an automorphism of the product torus. Variables in distinct rows
are independent as well. Parallel edges count separately. The support
matrix has row and column sums $k$ and has the identity matching.
Lemma~\ref{le:per} gives an integral at least $s c_k$ for each block.
Adding the $N/s$ bounds proves \eqref{eq:boundB}. The representation in a
coset basis is monomial in the characters. The nonzero determinant
almost everywhere on each of the finitely many blocks proves the last
assertion.
\end{proof}

\section{The initial face of the Alexander polynomial}\label{sec:alex}

Let $X$ be a compact connected orientable three-manifold with empty
or toroidal boundary, $G=\pi_1X$, and $D\le G$ have finite index.
Write $X_D$ for the corresponding cover, $\Gamma=D_{\mathrm{ab}}/
\Tor D_{\mathrm{ab}}$, and $R=\Z[\Gamma]$. The first homology of the
free abelian cover of $X_D$ is the $R$-module
$H_1(\ker(D\to\Gamma);\Z)$. Write $\Delta_D$ for its order, which
is the greatest common divisor of its zeroth Fitting minors, up to a
signed monomial. The order is zero for a module of positive rank.

\begin{theorem}\label{th:alex}
For the manifold of Lemma~\ref{le:glue} and every fully invariant
finite-index subgroup $D\le G$, the polynomial $\Delta_D$ is nonzero
and satisfies
\begin{equation}\label{eq:alex}
                  m(\Delta_D)\ \ge\ [G:D]c_k .
\end{equation}
\end{theorem}

The following comparison proves the theorem and also applies to the
double-cover and link constructions.

\begin{lemma}[Relative determinant and initial face]\label{le:initial}
Suppose $b_1(X_D)\ge2$. Cut $X$ along a connected, properly embedded,
oriented two-sided surface $S$ with connected complement. Denote the cut
manifold by $W$ and the cohomology class dual to $S$ by $\psi$. Use the
sign of $\psi$ for which the outgoing attachment in the mapping cone
has positive weight. Suppose the based relative complex of $(W,S_-)$,
with its group-ring coefficients extended to $\Z G$, reduces by simple
cell cancellations and elementary basis changes to a square differential
$P$ in degrees two and one. Put
\[
\rho=\Ind_D^G(d\mapsto[d]),\qquad P_D=\det\rho(P)\in R ,
\]
where $\rho$ is extended linearly and evaluated entry by entry. If
$P_D\ne0$, then $\Delta_D\ne0$. The sum $I_D$ of its terms of least
weight with respect to $\psi|_D$ satisfies
\[
 I_D \doteq P_D,\qquad m(\Delta_D)\ge m(I_D)=m(P_D).
\]
Here $\doteq$ means equality up to a signed monomial in $R$. The
statement uses finite index, and applies to subgroups $D$ that are
non-normal in $G$.
\end{lemma}

\begin{proof}
The character $\psi$ vanishes on the vertex group of the cut
decomposition. Write $\psi_D:\Gamma\to\Z$ for the map induced by its
restriction, and $\mathcal K=\operatorname{Frac}R$. In the coset basis
the matrices of $\rho(g)$ are monomial and their determinants are signed
elements of $\Gamma$. We use the torsion convention in which an
acyclic two-term complex in degrees two and one has torsion
$\det\partial_2$.

Twist $\rho$ by $\rho(g)\mapsto t^{\psi(g)}\rho(g)$. The cellular complex of $X$
can be obtained from a cylinder on the glued surface, as in the
surface-cutting description of twisted Alexander invariants \cite{FK}.
Over $\mathcal K(t)$ it is the based mapping cone of
\begin{equation}\label{eq:cone}
 i_- - t j_+: C_*(S_-;\rho)\otimes\mathcal K(t)
       \longrightarrow C_*(W;\rho)\otimes\mathcal K(t).
\end{equation}
The second map includes the gluing homeomorphism, the outgoing
inclusion and parallel transport along the stable letter in $\rho$.
To see the power of $t$, lift the cells of $W$ to one fundamental
region of the cyclic cover. The bases of each prism lie in that region
and its next translate. They give the two terms of \eqref{eq:cone}.
Its side faces give the shifted surface differential. Take $i_-$ to
be a cellular inclusion, using a cellular approximation for the second
attachment. In these bases all cone differentials are defined at $t=0$.

At zero, cancelling the identical pairs of surface cells in the cone
of $i_-$ gives $C_*(W,S_-;\rho)$. The assumed reductions give the square
matrix $\rho(P)$ in degrees two and one. Each prism cancellation is a
unit pivot, and elementary basis changes have determinant one.
Relative handle CW structures and their cellular subdivisions give
the same simple structure. Changing lifts contributes only determinants
of group elements, hence signed monomials in $R$. In the opposite
module convention the relative matrix is also transposed and its group
elements inverted. On the unitary torus this takes the adjoint and
leaves its absolute determinant unchanged. Fix one convention throughout.

Since $P_D\ne0$, the complex at zero is acyclic. Choose boundary bases
using minors nonzero at zero. The same minors prove generic acyclicity
and compute the torsion $\mathcal T(t)$ of the cone over $\mathcal K(t)$.
Their denominators are units in the local ring $\mathcal K[t]_{(t)}$,
so torsion can be evaluated there and
\begin{equation}\label{eq:constant}
                  \mathcal T(0)\doteq P_D .
\end{equation}
Here $\doteq$ denotes equality up to a signed element of $\Gamma$.

On the other hand, the coefficient system on the cover is
$d\mapsto[d]t^{\psi(d)}$. To compare its induced system with the
twisted system in \eqref{eq:cone}, choose representatives $a_i$ for
the cosets $G/D$. If $g a_j=a_i d$, the coefficient of the induced
system has exponent
$\psi(d)=\psi(g)+\psi(a_j)-\psi(a_i)$.
Conjugating $t^{\psi(g)}\rho(g)$ by the diagonal matrix with entries
$t^{-\psi(a_i)}$ gives precisely this exponent. The cellular
induction isomorphism groups the lifts of each cell into these cosets.
The resulting basis changes contribute only signed monomials in
$\Gamma$ and $t$. Finally, the cover character is obtained by applying the automorphism
\[
 \Theta:\mathcal K(t)\longrightarrow\mathcal K(t),\qquad
 \Theta(t)=t,\qquad \Theta(\gamma)=\gamma t^{\psi_D(\gamma)}
 \quad(\gamma\in\Gamma)
\]
to the ordinary universal character of $D$. Thus the ordinary universal
complex is acyclic over $\mathcal K$. The Milnor--Turaev identification
for $b_1\ge2$ \cite[Theorem 5.4]{Mass}\cite[Propositions 1 and 2]{FV}
therefore gives
$\Delta_D\ne0$ and
\begin{equation}\label{eq:univ}
             \mathcal T(t)=\pm\gamma_0\,t^j\Theta(\Delta_D)
          \qquad(\gamma_0\in\Gamma,\ j\in\Z).
\end{equation}
To compare the Alexander-module conventions, the based Alexander module
surjects onto the augmentation ideal of $R$ with kernel $M_D$. At every
height-one prime the augmentation ideal is free of rank one, so the
first Alexander polynomial in the based convention is the order of
$M_D$ used here.
The right-hand side is Laurent polynomial in $t$. By
\eqref{eq:constant} it is regular and nonzero at zero. Its constant
coefficient is therefore, up to a signed monomial, the sum of the terms
of $\Delta_D$ at minimum $\psi_D$-weight. Writing this sum as $I_D$, we
obtain $m(I_D)=m(P_D)$.

For almost every $\chi\in\widehat\Gamma$ the value $I_D(\chi)$ is
nonzero. After removing the lowest power of $t$, the specialization
$\Delta_D(\chi t^{\psi_D})$ is then an ordinary polynomial with constant
term $I_D(\chi)$. Jensen's circle formula gives
\[
 \int_\T \log|\Delta_D(\chi t^{\psi_D})|\,dt
       \ \ge\ \log|I_D(\chi)|.
\]
For each fixed $t\in\T$ the translation
$\chi\mapsto\chi t^{\psi_D}$ preserves Haar measure. Integrability
of $\log|\Delta_D|$ on the character torus and Fubini give
$m(\Delta_D)\ge m(I_D)=m(P_D)$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:alex}]
The free quotient and rational transfer give
$b_1(X_D)\ge b_1(X)\ge k-1\ge2$. The relative handle complex has
the single Fox differential $B$ in \eqref{eq:B}. With $\rho$ as
in Lemma~\ref{le:initial}, Proposition~\ref{pr:ind} shows that
$\det\rho(B)$ is nonzero and has Mahler measure at least $[G:D]c_k$.
Lemma~\ref{le:initial} transfers this bound to $\Delta_D$.
\end{proof}

\section{Abelian covers and a profinitely cofinal tower}\label{sec:tower}

The following comparison between Alexander module coinvariants and ordinary
homology also appears in the study of prescribed primary torsion
\cite{Primary}. We include the integral argument to track its effect on
the exponential rate.

\begin{lemma}\label{le:ab}
Let $D$ be the fundamental group of a connected finite complex. Put
$\Gamma=D_{\rm ab}/\Tor D_{\rm ab}\cong\Z^r$ with $r\ge1$,
$K=\ker(D\to\Gamma)$, and $M=H_1(K;\Z)$. Suppose its order
$\Delta$ over $\Z[\Gamma]$ is nonzero. For
$D(n)=\ker(D\to\Gamma/n\Gamma)$ one has
\[
 \lim_{n\to\infty}\frac{\log|\Tor H_1(D(n);\Z)|}{n^r}
                       = m(\Delta).
\]
\end{lemma}
\begin{proof}
The cellular chain complex of the free abelian cover and Noetherianity
show that $M$ is a finitely generated $\Z[\Gamma]$-module. For the
dual algebraic $\Gamma$-action its entropy is $m(\Delta)$ by the
entropy formula and the addition theorem \cite{LSW,Schmidt}.
The group of $n\Gamma$-periodic points is dual to
$M_n=M_{n\Gamma}$, the coinvariants by $n\Gamma$. It has
$|\Tor M_n|$ connected components. Dimitrov's periodic component
theorem for these grids \cite[Theorem 1(A)]{Dimitrov} gives
\begin{equation}\label{eq:dim}
             \lim_{n\to\infty} n^{-r}\log|\Tor M_n|=m(\Delta).
\end{equation}
The five-term integral homology exact sequence of
$1\to K\to D(n)\to n\Gamma\to1$ gives
\[
 \bigwedge^2(n\Gamma)\longrightarrow M_n
   \longrightarrow H_1(D(n);\Z)\longrightarrow n\Gamma\longrightarrow0.
\]
Write $J_n$ for the transgression image and $Q_n=\Gamma/n\Gamma$.
Conjugation by $D$ acts trivially on $n\Gamma$. Equivariance of the
five-term sequence thus makes $J_n$ pointwise fixed by $Q_n$.
Furthermore $J_n$ is generated by at most $\binom r2$ elements.
The norm on $M_n$ factors as
\[
 M_n \longrightarrow (M_n)_{Q_n}=M_\Gamma
      \longrightarrow M_n,\qquad [x]\longmapsto\sum_{g\in Q_n}gx
      \quad\text{in the second map}.
\]
The first map takes torsion to torsion. Let $e$ be the exponent of
$\Tor M_\Gamma$, which is finite since $M$ is finitely generated over
$\Z[\Gamma]$. If $y\in\Tor J_n$, the norm sends $y$ to $n^r y$, and
the displayed factorization gives $e n^r y=0$. Therefore
\[
 |\Tor J_n|\le (e n^r)^{\binom r2}.
\]
The kernel of the homology map on $\Tor M_n$ is exactly $\Tor J_n$.
Its image consists of torsion elements, so this comparison loses at
most $O_D(\log n)$ in the logarithm. This proves the lower limit by
\eqref{eq:dim}. Additional torsion can arise from quotienting by the
free part of $J_n$, so we obtain the upper limit separately from
L\^e's abelian covering formula \cite{LeAb}\cite[Equation (1.5)]{Le}.
Its hypothesis on the shortest nonzero vector holds for $n\Gamma$.
The Alexander polynomial in that formula is $\Delta$, since $M$ has
rank zero. This proves the limit in the stated normalization.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Let $G=\pi_1X$ for $X$ in Lemma~\ref{le:glue} and put
\[
 C_a=\bigcap_{[G:L]\le a}L .
\]
This is a finite-index subgroup because $G$ is finitely generated.
For any endomorphism $\phi:G\to G$ the inverse image of a subgroup of
index at most $a$ has index at most $a$. Thus $\phi(C_a)\subset C_a$.
The decreasing sequence $(C_a)$ is profinitely cofinal. Its intersection
is trivial since a finitely generated linear group in characteristic zero
is residually finite and $G$ is a hyperbolic three-manifold group.

Start with $U_0=G$. After $U_{i-1}$ has been chosen take
$a\ge\max(i,[G:U_{i-1}])$ and $D=C_a$. Then $D\subseteq U_{i-1}$.
For this fixed group apply Lemma~\ref{le:ab} and
Theorem~\ref{th:alex}. Since $[G:D(n)]=[G:D]n^{b_1(D)}$, we obtain
\[
 \liminf_{n\to\infty}q_X(X_{D(n)})\ \ge\
           \frac{m(\Delta_D)}{[G:D]}\ \ge\ c_k.
\]
Choose $n$ sufficiently large that the degree strictly increases and
$q_X(X_{D(n)})\ge c_k-1/i$, and put $U_i=D(n)$. This subgroup is fully
invariant in $G$. Indeed every endomorphism preserves $D$, and its
restriction induces an endomorphism on the functorial quotient
$D_{\rm ab}/\Tor D_{\rm ab}$ and on its quotient modulo $n$. The
inclusions $U_i\le C_i$ give profinite cofinality and hence trivial
intersection. This proves \eqref{eq:main}. L\^e's upper bound \cite{Le}
bounds the sequence from above, so it has a convergent cofinal subsequence.
For a fixed finite-index $V\le G$ the tower is eventually contained in
$V$ and is normal there. Any subgroup of finite index in $V$ has finite
index in $G$. In this tail the degree relative to $V$ is divided by
$[G:V]$, proving the last assertion.
\end{proof}

\begin{corollary}\label{cor:fiber}
The base with positive growth in a fully invariant tower can also be taken
to be the mapping torus of an orientation-preserving pseudo-Anosov on a
closed surface. More precisely, there is a fully invariant finite-index
fibered subgroup $V\le G=\pi_1X_k$. For $v=[G:V]$, every fully invariant
finite-index $D\le V$ satisfies
\[
                     m(\Delta_D)\ge v c_k [V:D].
\]
The base $X_V$ has a tower fully invariant in $V$ with lower rate at
least $v c_k$.
\end{corollary}
\begin{proof}
Virtual fibering \cite{Agol} gives a finite-index surface bundle subgroup
of $G$. Some $C_a$ is contained in it. A finite cover of a closed
surface bundle fibers with connected fiber by dividing the restricted
fibered class by its divisibility. Take $V=C_a$. Its hyperbolicity
forces the monodromy to be pseudo-Anosov. Full invariance is transitive,
so Theorem~\ref{th:alex} applies to every fully invariant $D\le V$.
Repeat the construction of Theorem~\ref{th:main} using the intersections
of bounded-index subgroups of $V$ as intermediate groups.
\end{proof}

\section{Characteristic towers over rational homology spheres}\label{sec:qhs}

\subsection{The two caps and the marked free quotient}

We use the cobordism $W$ with boundary $S_-\sqcup S_+$ from
Section~\ref{sec:cob}. Write $F=\langle z_1,\ldots,z_{k-1}\rangle$
and let $\iota\in\operatorname{Aut}(F)$ send each $z_j$ to $z_j^{-1}$.
Put $Q=F\rtimes_\iota C_2$, where $C_2$ is the group of order two.
For a free orientation-reversing involution $\tau$ on a closed oriented
surface $S$, set
\[
 J_\tau=(S\times[-1,1])/\bigl((x,t)\sim(\tau x,-t)\bigr).
\]
This is the orientable interval bundle over the nonorientable surface
$S/\tau$. We identify $\partial J_\tau$ with $S$ at $t=1$.
Its double cover $S\times[-1,1]$ is classified by the orientation
character of $S/\tau$. Ferrari, Kolpakov and Reid describe the related
boundary identification for a free orientation-preserving involution
\cite[Example 3.3]{FKR}.

\begin{lemma}\label{le:caps}
There are free orientation-reversing involutions $\tau_\pm$ of $S_\pm$
such that $M=J_{\tau_-}\cup W\cup J_{\tau_+}$ is a rational homology
three-sphere, and the map $r_W:\pi_1W\to F$ of Lemma~\ref{le:epi}
extends to $\theta:\pi_1M\to Q$. On each cap the composite with
$Q\to C_2$ is its orientation character. If $E_\pm$ is the set of
slopes of essential annuli of $W$ on $S_\pm$, the involutions may
also be chosen so that $\tau_\pm(E_\pm)\cap E_\pm$ is empty.
\end{lemma}

\begin{proof}
\emph{The marked involutions.}
Thicken a graph with
vertices $v_0,\ldots,v_k$ and two edges between $v_0$ and $v_j$
for each $1\le j\le k$ to an oriented genus-$k$ handlebody $H$.
Use the antipodal involution on each vertex ball and exchange the two
one-handles for each pair of edges, placing their attaching discs in
antipodal pairs. The result is an orientation-reversing involution of
$H$ with fixed points only at the ball centres. Its restriction to
$\partial H$ is free. On $\pi_1(H,v_0)=F_k$ it inverts each member
of the basis formed by going out on one edge and returning on its mate.
The marked epimorphism of either boundary of $W$ in Lemma~\ref{le:epi}
can be written, after a surface marking, as
\[
 \pi_1(\partial H)\longrightarrow F_k\longrightarrow F ,
\]
where the second map forgets the last basis element. This is the
strong equivalence theorem for epimorphisms of closed orientable
surface groups \cite[Theorem 3.15]{MM}.

The model gives a homomorphism $\pi_1(\partial H/\tau)\to Q$.
Indeed the group of lifts of the involution and the identity to the
universal cover of $H$ is $F_k\rtimes C_2$. The lift fixing a chosen
point over $v_0$ has order two and gives the indicated basis-inverting
action. A loop of $\partial H/\tau$ lifts to a path of $\partial H$
from $x$ to $x$ or $\tau x$. Lifting that path further to the universal
cover of $H$ gives its element of this extension. Equivalently,
this is the map on fundamental groups of the $C_2$ homotopy quotients
induced by the equivariant boundary inclusion. Forgetting the last
generator is equivariant, giving the map to $Q$. On the boundary
subgroup it restricts to the marked epimorphism, up to a base path
conjugation. On the quotient $C_2$ it records the two sheets of the
orientation cover. Changing the surface marking by a disk twist
preserves the marked epimorphism up to inner automorphism
\cite{Hensel}. Hence such changes on the two ends are available
independently. The maps of the two caps and $r_W$ patch by van Kampen,
after conjugating the cap maps to agree on their boundary groups.

\emph{Rational homology.}
We next choose the markings to kill rational first cohomology.
Both boundary inclusions identify $H^1(W;\Q)$ with $H^1(S_\pm;\Q)$
by the relative handle differential $k$ and Poincar\'e--Lefschetz
duality. The two induced surface pairings agree up to orientation
sign, since the oriented boundary of $W$ represents zero in $W$.
For either end, restriction of $H^1(J_\tau;\Q)$ to its boundary
identifies it with the $+1$ eigenspace of $\tau^*$ by transfer.
Mayer--Vietoris for the tree of three pieces thus identifies
$H^1(M;\Q)$ with the intersection of the two transported $+1$
eigenspaces. Each is Lagrangian, as the involution is anti-symplectic.

At the positive end the $-1$ eigenspace is
$L=\operatorname{im}(H^1(H;\Q)\to H^1(\partial H;\Q))$. It has
dimension $k$ and the model involution acts on it by $-1$. Write $P$
for the complementary $+1$ eigenspace and identify $L=P^*$ using
the symplectic form. Twist equally about the boundaries of a complete
system of $k$ disjoint meridian discs. Their Poincar\'e duals on
$\partial H$ form a basis of $L$. The transvection formula therefore
sends $P$ to the graphs of $mT:P\to P^*$ as the common twist power
$m$ varies. Up to an overall sign, $T$ is the sum of the squares of
this basis of covectors and is positive definite. If $U$ is the
Lagrangian transported from the other end, let $P_0$ be its projection
to $P$. Then $U\cap L$ is the annihilator of $P_0$, and $U$ modulo
this annihilator is the graph of a symmetric form $T_0$ on $P_0$.
The intersection with the graph of $mT$ projects isomorphically
onto the kernel of the symmetric form $mT|_{P_0}-T_0$ on $P_0$.
The leading term in its determinant is nonzero by positive
definiteness of $T|_{P_0}$, so the kernel vanishes for all
sufficiently large $|m|$. If $P_0=0$, the intersection is already
zero. Conjugating the positive-end
involution by the chosen twist makes the two eigenspaces transverse.
The resulting $M$ is closed and orientable, so it is a rational
homology three-sphere.

\emph{Annular slopes.}
It remains to move annulus slopes while fixing these eigenspaces.
In the marked handlebody choose a separating meridian $d$. A
pseudo-Anosov handlebody mapping class sends $d$ a distance greater
than two in the curve graph after a sufficiently large power
\cite{Hensel,MasMin}. The resulting two separating meridians fill the
surface. The positive twist about one and the negative twist about
the other have pseudo-Anosov product $\beta_0$ by \cite{Penner}.
Each twist acts trivially on surface homology and preserves the
marked epimorphism. We may choose a conjugate $\beta$ of $\beta_0$
by a power of $T_d$ whose backward limiting projective measured
lamination $\lambda$ is moved by the current involution $\tau$.
To see this, let $\lambda_0$ be the corresponding lamination for
$\beta_0$. If $\tau$ fixes $\lambda_0$ and $d$, it sends
$T_d^j\lambda_0$ to $T_d^{-j}\lambda_0$, a different projective
class for $j\ne0$ since $\lambda_0$ fills. If $\tau(d)\ne d$,
the classes $T_d^j\lambda_0$ converge to $[d]$ as $j\to+\infty$,
and their $\tau$-images converge to $[\tau(d)]$. If $\tau$ already
moves $\lambda_0$, take $\beta=\beta_0$.

Replace $\tau$ by $\tau_l=\beta^l\tau\beta^{-l}$. Its homological
action and the boundary marking into $F$ are preserved. If $E$ is
nonempty, Lemma~\ref{le:annular-slopes} gives an essential curve $a$
with zero geometric intersection with every member of $E$.
If $\tau_l(E)\cap E$ were nonempty for arbitrarily large $l$,
there would be a curve disjoint from both $a$ and $\tau_l(a)$.
After applying $\beta^{-l}$ and taking a subsequence in projective
measured lamination space, its limit would have zero intersection
with both $\lambda$ and $\tau\lambda$. The backward iterates of
$a$ converge to $\lambda$, and this filling lamination is uniquely
ergodic. The only projective class with zero intersection with it
is $\lambda$ itself. This contradicts $\tau\lambda\ne\lambda$.
Here we use the usual projective lamination compactification,
continuity of intersection after normalizing by length, and
pseudo-Anosov dynamics \cite{FM}. Choose $l$ on each end separately.
\end{proof}

\subsection{Full invariance and the two determinant contributions}

\begin{lemma}\label{le:modp-sections}
Let $p$ be a prime and write $\Phi_p(B)=[B,B]B^p$ for the kernel
of the mod-$p$ abelianization of a group $B$. Let $G$ be finitely
generated and $\theta:G\twoheadrightarrow F\rtimes E$ an epimorphism,
where $E$ is a finite elementary abelian $p$-group acting trivially
on $F/\Phi_p(F)$. Put $K=\theta^{-1}(F)$ and $J=\Phi_p(G)$.
There are cofinally many finite-index subgroups $D$ fully invariant
in $G$, contained in $K$, with the following simultaneous property.
For every section $s:F\to K$ of $\theta|_K$, the restriction of
$s\theta|_K$ retracts $D$ onto $D\cap s(F)$. Every fully invariant
finite-index subgroup of $J$ has this property.
\end{lemma}

\begin{proof}
The quotient $G/K$ is elementary abelian of exponent $p$, so $J\le K$.
The semidirect product has mod-$p$ abelianization
$(F/\Phi_p(F))\times E$. In particular $\theta(J)\subseteq\Phi_p(F)$.
It follows that $s\theta(J)\subseteq\Phi_p(s(F))\subseteq J$ for
every such section. Each $s\theta|_J$ is an endomorphism of $J$, and
$J$ itself is fully invariant of finite index in $G$. Full invariance
is transitive. Thus any fully invariant finite-index $D\le J$ is
fully invariant in $G$ and is preserved by all these retractions.
Each fixes $D\cap s(F)$ pointwise and maps $D$ into that intersection.
The intersections of all subgroups of $J$ of bounded index supply
cofinally many choices even relative to $G$, since $J$ is finitely
generated of finite index.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:qhs}]
Let $G=\pi_1M$ and let $K$ be the kernel of $G\xrightarrow{\theta}
Q\to C_2$. The associated connected double cover $X$ consists of
two copies $W_1,W_2$ of $W$, glued at each end by $\tau_\pm$ through
product collars. This follows because the orientation character on a
cap is onto $C_2$ and is trivial on its boundary group, and its double
cover is the product with its two boundary identifications related by
$\tau_\pm$. The character on $W$ is trivial. Both seams are
incompressible and $X$ is irreducible by the incompressible gluings.
Since $\tau_\pm(E_\pm)\cap E_\pm=\varnothing$,
Lemma~\ref{le:annular-slopes} gives atoroidality.

Cut along the negative seam only. The result is the connected
cobordism $C=W_1\cup_{S_+} W_2$ with two negative ends. If $X$ were
Seifert fibered, its nonseparating closed incompressible seam of
genus $k$ would be horizontal and its complement would be an interval
bundle. With these two boundary components that bundle would be a
product. In fact $H_1(C,S_-^{(1)};\Z)$ has order $k^2$. The
relative groups for $(W,S_-)$ and $(W,S_+)$ each consist of
$\Z/k$ in degree one, by the handle differential and integral
duality. Excision in the exact sequence of the triple
$S_-^{(1)}\subset W_1\subset C$ gives
\[
 0\longrightarrow\Z/k\longrightarrow H_1(C,S_-^{(1)};\Z)
 \longrightarrow\Z/k\longrightarrow0 ,
\]
which proves the claim.
Hyperbolization now makes $X$ hyperbolic. The manifold $M$ is
irreducible by gluing the interval bundles and $W$ along their
incompressible boundaries. Its fundamental group has no $\Z^2$
since $K$ has none, and a Seifert fibration would lift to $X$.
Its incompressible boundary gluing surfaces make $M$ Haken, so the
same hyperbolization theorem applies to $M$ \cite{Otal}.

We give the group argument ensuring full invariance over $M$.
Within $K$, let $A_j$ be generated by the $k-1$ prefixes of
\eqref{eq:B} in $W_j$, for $j=1,2$. On each $A_j$ the map $\theta$
is an isomorphism onto $F$. On the first copy this follows from
Lemma~\ref{le:epi}. On the second, the two vertex groups are
conjugate in $G$ by an element mapping to the nonidentity coset
of $F$ in $Q$, which normalizes $F$. The map $\theta$ is onto $Q$,
since $W$ maps onto $F$ and each cap supplies the other coset.
Let $s_j:F\to A_j$ be the two inverse markings.
The action of $\iota$ on $F/\Phi_2(F)$ is trivial. By
Lemma~\ref{le:modp-sections}, with $J=\Phi_2(G)$, every fully invariant
finite-index subgroup $D\le J$ is fully invariant in $G$, and
$s_j\theta$ retracts it onto $D\cap A_j$ for both $j$.

Put $N=[K:D]$ and let $B_j$ denote the relative Fox element
\eqref{eq:B} of $W_j$. For the induced representation
$\rho_\chi=\Ind_D^K\chi$, with $\chi$ on the free abelian character
torus of $D$, the proof of Proposition~\ref{pr:ind} gives
\[
  \int\log|\det\rho_\chi(B_j)|\,d\chi \ \ge\ Nc_k
  \qquad(j=1,2).
\]
Indeed that proof uses normality in $K$ and the retraction
$D\to D\cap A_j$ to give Haar characters on every $A_j$-orbit.
The two estimates are integrated over the same torus. Additivity of
the integral of their logarithms requires no independence between them.

The based relative complex of $(C,S_-^{(1)})$ has a filtration
by its first cobordism. The two relative handle complexes are those
of $(W_1,S_-^{(1)})$ and $(W_2,S_+^{(2)})$. Their differentials
are $B_1$ and $B_2^*$ up to signed group units, where
$*$ inverts group elements. For the second complex one turns the
handle decomposition upside down. In dimension three the original
two-handle becomes a one-handle and conversely. In the intersection
formula for the differential each lifted attaching--belt intersection
is read in the opposite direction, inverting its deck element, with
an overall orientation sign. Concatenating the relative handle
decompositions gives two relative one-cells and two relative two-cells.
The first copy is a subcomplex. With its cells listed first, the
differential after inducing coefficients has the form
\[
 \begin{pmatrix}
  \rho_\chi(B_1) & *\\
  0 & \rho_\chi(B_2^*)
 \end{pmatrix}
\]
up to basis changes of unit determinant in absolute value. The
off-diagonal block records attaching paths in the first copy.
For unitary $\rho_\chi$, the second diagonal block
has the same absolute determinant as $\rho_\chi(B_2)$. Consequently
the logarithmic Mahler measure of the relative determinant is at
least $2Nc_k$.

The negative seam is dual to a primitive class on $X$. In the
surface-cutting cone for that class the specialization at zero is
the relative complex just computed. Its determinant is a nonzero
Laurent polynomial. Also $b_1(D)\ge b_1(K)\ge k-1$ by transfer and
the free quotient. Lemma~\ref{le:initial} applies and gives
\[
                     m(\Delta_D)\ge 2[K:D]c_k=[G:D]c_k .
\]
Finally, inside $J$ take the intersections of all subgroups of
index at most $a$. These are fully invariant and cofinal. At each
stage choose such a $D$ inside the previous level and inside every
subgroup of $G$ of index at most the stage number. This is possible
since $J$ has finite index in $G$. Lemma~\ref{le:ab} supplies an
abelian congruence refinement $D(n)$ whose logarithmic torsion
divided by $[G:D(n)]$ is at least $c_k-1/i$ at stage $i$, with
strictly larger degree. This refinement is fully invariant in $D$
and hence in $G$. Residual finiteness gives trivial intersection.
Since $c_k\to\infty$, L\^e's upper bound
$\vol(M_k)/(6\pi)$ for these residual normal towers proves the
volume assertion \cite{Le}.
\end{proof}

The original group surjects onto $Q/\Phi_2(Q)\cong(\Z/2)^k$.
In particular the bases have $\dim_{\F_2}H_1(M_k;\F_2)\ge k$ even
though $b_1(M_k)=0$. The tower levels have $b_1\ge k-1$ by the
free quotient of $K$ and transfer. For sequences whose members are
themselves rational homology spheres, Abdurrahman, Adve, Giri, Lowe
and Zung give an exponential
torsion bound under a bounded-rank assumption and a uniform spectral
gap on coclosed one-forms \cite{AAGLZ}.

\section{An exposed triangle suffices}\label{sec:triangle}

For two free generators the estimate obtained by inserting the permanent
of a trivalent graph into Lemma~\ref{le:per} has a negative right-hand
side. We give a positive bound after a fixed finite cover. Throughout
this section $c_5=\frac12\log(128/125)$ and $\eta=c_5/5$.

\begin{lemma}\label{le:five}
Let $R$ be the rose on $a,b$. There is a connected five-sheeted cover
$R_0\to R$ with the following property. Let $R'\to R$ be any connected
$s$-sheeted cover factoring through $R_0$. Write $E=\pi_1R'$ and let
$\xi$ range over its unitary character torus. Then
\[
 \int\log\left|\det\Ind_E^{\pi_1R}\xi(1+a+b)\right|\,d\xi
       \ \ge\ s\eta .
\]
The notation inside the determinant denotes the linear extension of the
induced representation to the group ring.
\end{lemma}
\begin{proof}
The five vertices are $o,L_1,L_2,R_1,R_2$. Retain the following arrows:
\[
 o\to L_i,\qquad L_i\to R_j,\qquad R_j\to o
                         \quad (1\le i,j\le2).
\]
Use label $a$ on $oL_1,R_1o,L_1R_1,L_2R_2$ and label $b$ on the
other four arrows. Complete the two permutations by $R_2L_2$ with
label $a$ and $R_1L_1$ with label $b$. This specifies $R_0$ and its
retained directed subgraph. Each vertex has $s/5$ lifts in $R'$.

As in Proposition~\ref{pr:ind}, assign independent Haar phases to all
lifted generator edges. Multiply the weights above the two completion
arrows by a common complex variable $t$. For fixed $|t|=1$ the joint
law is unchanged. Jensen's formula shows that the expected logarithmic
determinant at $|t|=1$ is at least its expectation at $t=0$, once the
latter determinant is nonzero almost everywhere.

At zero the matrix is the identity plus the retained arrows. Use the
convention that a path product follows its arrows, or transpose the
entire matrix. Let $A_i,B_{ij},C_j$ be the weighted permutations in the
three successive layers. Eliminating the four nonroot diagonal blocks,
which are identities in an upper triangular submatrix, leaves
\[
                     I+\sum_{i,j} A_i B_{ij} C_j .
\]
Here the plus sign is due to the three arrows in each return path.
Conditional on all $A_i,C_j$, the four middle arrow families use
disjoint independent phases. The four summands are permutations with
independent Haar weights in every row of each summand. Multiplication
of each row by a fresh independent phase randomizes the identity entry
as in Proposition~\ref{pr:ind}. The support has five labels in each row
and column. Lemma~\ref{le:per} gives a nonzero determinant almost
everywhere and an expected logarithm at least $(s/5)c_5$. All nonzero
Laurent polynomials used in the Jensen step have integrable logarithm.
\end{proof}

We next arrange the character surjectivity needed for these estimates
in covers regular over the original group.

\begin{lemma}\label{le:hall}
Let $B$ be a finitely generated subgroup of $G$ and let $p:G\to F$
be a homomorphism to a finitely generated free group, injective on $B$.
Given a finite-index normal $E\lhd G$ and a finite-index subgroup
$B_0\le B$, there is a finite-index normal $D\lhd G$, contained in $E$,
such that $D\cap B\le B_0$ and $D\cap B$ is a retract of $D$.
\end{lemma}
\begin{proof}
Write $B'=p(B)$ and $C=p(B\cap E\cap B_0)$, of finite index in $B'$.
Hall's theorem gives a finite-index subgroup $U\le F$ containing $C$
as a free factor \cite{Hall}. Subgroup separability of $C$ in $F$,
also part of Hall's theorem, lets us shrink $U$ by intersection with
finitely many finite-index subgroups containing $C$ until $U\cap B'=C$:
exclude representatives of the nonidentity cosets of $C$ in $B'$.
The free factor property persists. Indeed, in a covering graph of
a rose for a basis adapted to a free factor, the component above its
subrose is an embedded subgraph, whose fundamental group is a free
factor by extending a spanning tree.
Take the normal core $K$ of $U$ in $F$. The same graph argument
makes $K\cap C=K\cap B'$ a free factor of $K$. Set
$D=E\cap p^{-1}(K)$. Since $p|_B$ is injective and $K\cap B'\le C$,
it identifies $D\cap B$ with $K\cap B'$ and puts $D\cap B$ in $B_0$.
Compose $p|_D$ with the free factor retraction of $K$ and the inverse
of this identification.
\end{proof}

\begin{theorem}\label{th:face}
Let $M$ be a compact connected orientable three-manifold with empty
or toroidal boundary, $b_1(M)\ge2$, and residually finite fundamental
group $G$. Cut $M$ along a connected, properly embedded, oriented
two-sided surface dual
to a primitive class, with connected complement $W$ and incoming
surface $S$. Suppose that the relative based complex of $(W,S)$,
extended to $\Z G$, reduces by simple cell cancellations and elementary
basis changes to a two-term complex in degrees two and one with scalar
differential $P=\sum_{j=0}^s \epsilon_j g_j$, where
$g_0=1$, $\epsilon_j=\pm1$. Signed group units in the bases are allowed.
Suppose an integral character of $G$ has weight zero on
$g_0,\ldots,g_r$ and strictly positive weight on all remaining terms,
for some $r\ge2$. If all terms have weight zero the character may be zero.
Suppose also that $g_1,\ldots,g_r$ freely generate $B$, and that some
homomorphism from $G$ to a finite-rank free group is injective on $B$.
Then $M$ has a nested profinitely cofinal tower, regular over $M$,
satisfying
\[
 \liminf_i q_M(M_i)\ \ge\
 \begin{cases}
    \eta & r=2,3,\\
    \max\{\eta,c_{r+1}\} & r\ge4 .
 \end{cases}
\]
\end{theorem}
\begin{proof}
Apply Lemma~\ref{le:hall} to $B$. For $B_0$ use the stabilizer of
$o$ in the five-point action of Lemma~\ref{le:five} on the first two
generators, letting the others act trivially. Put $N=[G:D]$.
Since $D$ is normal and retracts to $D\cap B$, the induced characters
on each $B$-orbit in $\Ind_D^G\chi$ are Haar on the character torus of
$D\cap B$, by the stabilizer and conjugation argument of
Proposition~\ref{pr:ind}. That argument uses only these two properties
of $D$. Within each orbit all lifted generator-edge phases can therefore
be integrated independently. Apply Lemma~\ref{le:per} to all $r+1$
terms to obtain the bound $Nc_{r+1}$ when $r\ge4$. For the bound $N\eta$,
first give the edges of the last $r-2$ generators a common variable
and specialize it to zero by Jensen's formula. The graph on the first
two generators splits into covers of the five-vertex graph. To see
this, project the marked $B$-cover to its $B_0$-cover; every such component
maps locally bijectively onto the connected five-vertex graph.
Lemma~\ref{le:five} on the components gives $N\eta$. Generator signs
are absorbed into the Haar edge phases after a common overall sign.
In particular the face determinant is a nonzero Laurent polynomial.

Write $\alpha$ for the exposing character. In a coset basis
$\Ind_D^G(\chi z^{\alpha|_D})$ is conjugate to
$g\mapsto z^{\alpha(g)}(\Ind_D^G\chi)(g)$. For $|z|=1$ the change in
$\chi$ preserves Haar measure. At $z=0$ the determinant of the latter
evaluation of $P$ is the face determinant just bounded. Jensen's
formula thus gives the same lower bound for $m(\det\Ind_D^G(P))$,
where the induction here uses the universal free abelian character of
$D$. Rational transfer gives $b_1(M_D)\ge2$. Lemma~\ref{le:initial}
now gives the same bound for $m(\Delta_D)$.
Finally, at stage $i$ choose $E$ inside the preceding level and the
intersection of all subgroups of index at most $i$. These can be
taken normal in $G$. Choose $D$ as above, then use Lemma~\ref{le:ab}
to take a sufficiently large free abelian congruence cover $D(n)$
losing at most $1/i$ in the normalized estimate and increasing the index strictly. It is characteristic
in $D$ and hence normal in $G$. This gives the asserted tower.
\end{proof}

\begin{corollary}\label{cor:low-rank}
The closed construction of Sections~\ref{sec:cob} and \ref{sec:glue}
also gives fully invariant profinitely cofinal towers of positive
ordinary torsion rate for $k=3,4$, with lower rate at least $\eta$.
\end{corollary}
\begin{proof}
The topology of the two sections applies unchanged for $k\ge3$:
the consecutive boundary vectors are primitive and pairwise
nonproportional, the surfaces have genus at least three, and the
boundary epimorphisms have rank $k-1$. The subgroup $A$ is a retract
of $G$. Take the intermediate bounded-index intersections $D$ of
Section~\ref{sec:tower} inside the preimage under this retraction of
the five-sheeted subgroup used in Theorem~\ref{th:face}. Full invariance
then gives a retraction from $D$ to $D\cap A$, and $D\cap A$ is contained
in the chosen five-sheeted subgroup. The two-generator part of the proof
of Theorem~\ref{th:face} gives $m(\Delta_D)\ge [G:D]\eta$ at every
such stage. Its free abelian congruence refinements are fully invariant
in $G$ by the proof of Theorem~\ref{th:main}.
\end{proof}

\section{Alternating chain links}\label{sec:links}

Let $L_n$ be the alternating cyclic chain of $n$ unknotted components
with the link diagram and orientation of Duan
\cite[Example 6.7 and Figure 7]{DuanU}. Write
$M_n=S^3\setminus\operatorname{int}\nu L_n$ for its compact exterior.
The specified diagram fixes the twisting convention.

\begin{theorem}\label{th:chain}
For every $n\ge4$, the alternating chain-link exterior $M_n$ has a nested
profinitely cofinal tower of finite covers regular over $M_n$ with
\[
 \liminf_i\frac{\log|\Tor H_1(M_{n,i};\Z)|}{[M_{n,i}:M_n]}
 \ \ge\
 \begin{cases}
 \eta, &4\le n\le7,\\
 c_{\lfloor n/2\rfloor+1},& n\ge8 .
 \end{cases}
\]
In particular, the lower bounds are unbounded as $n$ varies. The case of three components after a fixed finite cover is addressed in Corollary~\ref{cor:magic}.
\end{theorem}
\begin{proof}
The connected Seifert surface $S$ of \cite[Example 6.7]{DuanU} cuts
$M_n$ open to a genus-$(n-1)$ handlebody $W$. Choose the cut
direction so the incoming surface is Duan's $\Sigma_+$. Duan writes
the two free groups of $\Sigma_+$ and $W$ using bases of size $n-1$.
Cancelling the
vertex pair in the relative mapping cylinder of their based graph
models leaves the Fox Jacobian in degrees two and one. These are spines
of the surface and handlebody with their simple structures.
In the matrix in \cite[Lemma 6.8]{DuanU}, row $i<n-1$ has $1$ in
column $i$ and $-s_i$ in column $i+1$, and the last row starts as
$(f_1,\ldots,f_{n-1})$. Subtracting the current entry in column $i$
times row $i$ from the last row clears that entry and adds its right
product with $s_i$ to the next entry. Iteration leaves the final
pivot
\[
 f_1s_1\cdots s_{n-2}+f_2s_2\cdots s_{n-2}
      +\cdots+f_{n-2}s_{n-2}+f_{n-1}.
\]
The first $n-2$ unit pivots can then be cancelled. With the values
in Duan's example, $s_i\cdots s_{n-2}=x_i x_{n-1}^{-1}$ and this
last pivot is $x_{n-1}P x_{n-1}^{-1}$, where
\[
                         P=1+y_1+\cdots+y_{n-1},
\]
and the $y_i=x_{n-1}\cdots x_i$ form a free basis of $\pi_1W$.
All additions and cancellations took place over the integral group
ring. They apply before taking determinants in the finite-dimensional
monomial representations.

Let $\psi$ be the class of $S$. The surface-cutting sequence contains
\[
 H_1(S;\Z)\xrightarrow{i_+-i_-}H_1(W;\Z)
   \longrightarrow H_1(M_n;\Z)\xrightarrow{\psi}\Z\longrightarrow0 .
\]
The middle groups have ranks $n-1$ and $n$; the latter is freely
generated by the meridians. The first arrow has rank zero and its target
is torsion-free. Thus the $[y_j]$ are an integral basis of the direct
summand $\ker\psi$. Every subset of $\{0,[y_1],\ldots,[y_{n-1}]\}$
containing zero is exposed by a character taking values zero and one
on these basis elements.

Number the components around the chain and retain a set of
$m=\lfloor n/2\rfloor$ mutually nonadjacent components. In the chain
diagram crossings occur only between adjacent components and there
are no self-crossings, so the subdiagram is an $m$-component unlink.
Filling back the deleted components along their meridians gives an
epimorphism $p:\pi_1M_n\to F_m$, the group of its exterior. In homology
this drops the deleted meridians and preserves the others. Since $\psi$
takes value one on each oriented meridian, the differences between
retained meridians and one deleted meridian lie in $\ker\psi$ and map to
a basis of $H_1(F_m;\Z)$. Accordingly, among the $p(y_j)$ one can choose
$m$ with independent images over $\Q$ in $H_1(F_m;\Q)$.
The subgroup they generate is free, has rank at least $m$ by this
independence, and is generated by $m$ elements. The map from the free
group on the selected $y_j$ is therefore an isomorphism onto its image,
by Hopficity of finite-rank free groups.
Expose precisely these terms and the identity. Theorem~\ref{th:face}
with $r=m$ proves the estimate. The link exteriors in question are
hyperbolic \cite[Remark 6.9]{DuanU}.
\end{proof}

Duan computed the relative universal and $L^2$-torsions of the cut
handlebody. Finite abelian refinements of a single exterior recover
the Mahler measure of its Alexander polynomial \cite{LeAb,SW}. The
regular towers in Theorem~\ref{th:chain} refine arbitrary prescribed
finite covers of the original exterior. Champanerkar and Kofman computed
volume-related rates in abelian covering towers of specific links in
the thickened torus \cite{CK}. Their abelian towers have nontrivial
intersection in the fundamental group of the hyperbolic base. The free quotient of the
chosen face provides the required estimates at these successive stages.

\begin{corollary}\label{cor:magic}
The alternating three-chain-link exterior has a connected finite cover
$Y$ with a profinitely cofinal tower of covers fully invariant in
$\pi_1Y$ and with lower rate at least $\eta$ measured over $Y$.
\end{corollary}
\begin{proof}
Use the handlebody $W$ and Seifert surface from the proof of
Theorem~\ref{th:chain} for $n=3$. That surface is norm-minimizing
\cite[Example 6.7 and Remark 6.9]{DuanU}, hence incompressible,
and van Kampen in the
cut decomposition embeds $A=\pi_1W=F(y_1,y_2)$ in $G=\pi_1M_3$.
The subgroup is geometrically finite. In fact the tameness and covering
theorems give geometric finiteness or a virtual surface fiber
\cite[Theorem 4.1.2]{AFW}. In the latter case there is a finite-index bundle subgroup
$G'$ with fiber subgroup commensurable with $A$ up to conjugation.
The cut character $\psi$ vanishes on $A$. A homomorphism to $\Z$
that vanishes on a finite-index subgroup of the fiber vanishes on the
fiber itself. The nonzero restriction of $\psi$ to $G'$ therefore
factors through the cyclic bundle
quotient, so $\ker\psi\cap G'$ is the finitely generated fiber group.
Then $\ker\psi$ is finitely generated, and Stallings's fibering theorem
\cite{StallingsFiber} would make $\psi$ fibered. In that case the
relative torsion of the cut product along an actual fiber would give
$C(M_3,\psi)=1$ by \cite[Theorem 1.1]{DuanG}. Duan computes
$C(M_3,\psi)=2/\sqrt3>1$ in \cite[Remark 6.9]{DuanU}. This
excludes the virtual fiber case. A geometrically finite subgroup of
a finite-volume hyperbolic three-manifold group is a virtual retract
\cite[(H.9)]{AFW}. Take a finite-index $V\le G$ containing $A$ with a retraction
$r:V\to A$, and let $Y$ be its cover.

Choose fully invariant finite-index $D\le V$ inside the inverse
image under $r$ of the five-sheeted subgroup from Lemma~\ref{le:five}.
Such $D$ may be taken inside every prescribed finite-index subgroup
of $V$ by the bounded-index intersections of Section~\ref{sec:tower}.
In the $A$-orbit decomposition of $\Ind_D^G\chi$, the sheets $D\backslash V$
give a total expected log determinant at least $[V:D]\eta$ for
$P=1+y_1+y_2$, by the retraction and Lemma~\ref{le:five}. Each
remaining orbit has a nonzero integral Laurent determinant in the
universal character of $D$. Indeed, specialize to the restriction of
$g\mapsto z^{\alpha(g)}$, where $\alpha(y_1)=\alpha(y_2)=1$. Such
$\alpha$ exists by the integral splitting in Theorem~\ref{th:chain}.
On an orbit the resulting matrix is diagonally conjugate to the
identity plus $z$ times the sum of two permutation matrices, so its
determinant has constant term one. Every nonzero integral Laurent
polynomial has nonnegative Mahler measure, by exposing a single
vertex monomial and applying Jensen's formula. The total determinant
is nonzero. Rational transfer gives $b_1(D)\ge b_1(M_3)=3$, so
Lemma~\ref{le:initial} gives $m(\Delta_D)\ge [V:D]\eta$.
Lemma~\ref{le:ab} and the diagonal construction inside $V$ finish the
proof. This assertion uses regularity over $Y$.
\end{proof}

\section{Comparison with the leading \texorpdfstring{\(L^2\)}{L2}-Alexander coefficient}
\label{sec:coefficient}

For the closed examples, the same relative differential occurs in
two measures of torsion. Write $I_D$ for the lowest face in
the cut direction in Theorem~\ref{th:alex}. Set
\[
 h_k=\left(\frac{(k-1)^{k-1}}{k^{\,k-2}}\right)^{1/2}.
\]
Let $C(X,\psi)$ denote the leading coefficient of the
$L^2$-Alexander torsion, normalized as in \cite{BAFH,DuanG}.

\begin{theorem}\label{th:comparison}
For the closed examples of Theorem~\ref{th:main} and the primitive
class $\psi$ dual to the construction surface,
\[
 C(X_k,\psi)=h_k .
\]
For every nested residual chain of fully invariant subgroups $D_i$
of finite index in $G=\pi_1X_k$, with $N_i=[G:D_i]$, one has
\[
 \log h_k-\tfrac12\log2
 \ \le\ \liminf_i\frac{m(I_{D_i})}{N_i}
 \ \le\ \limsup_i\frac{m(I_{D_i})}{N_i}
 \ \le\ \log h_k .
\]
In particular, for the ordinary torsion towers of Theorem~\ref{th:main}
the lower bound is within $\frac12\log2$ of the logarithm of this
leading coefficient for every $k$. The volume-normalized approximation
problem concerns the full $L^2$-torsion.
\end{theorem}
\begin{proof}
Both inclusions $S_\pm\to W$ induce rational homology isomorphisms:
on the incoming relative complex the differential is multiplication by
$k$, and on the outgoing side the assertion follows by duality.
In the infinite cyclic cover for $\psi$, every finite stack of copies of
$W$ has the rational homology of one copy of $S$, by Mayer--Vietoris.
The maps between stacks induce isomorphisms. Passing to their union
shows that its homology has dimensions $1,2k,1$ in degrees $0,1,2$,
respectively, with invertible deck action. A $d$-dimensional rational
vector space with an invertible deck action $A$ has order $\det(tI-A)$
over $\Q[t^{\pm1}]$, of degree $d$. Here degree means the difference of
highest and lowest exponent. The degree of the one-variable rational
torsion of $X_k$ is therefore $2k-2$. The Alexander lower bound for
the Thurston norm \cite[Theorem 1.1]{FK} gives
$\|\psi\|_T\ge 2k-2$. The genus-$k$ surface $S$ attains this bound.

Duan's relative torsion formula \cite[Theorem 1.1]{DuanG} now identifies
$C(X_k,\psi)$ with the $L^2$-torsion of $(W,S_-)$. By \eqref{eq:B}
this is the Fuglede--Kadison determinant of $B$. Since the displayed
generators freely generate $A\le\pi_1W$, induction from the subgroup
preserves the trace spectral measure of $B^*B$: the group ring trace
takes the coefficient of the identity in either group. Ben Aribi's free
group formula \cite{Ben} gives $\det_{\mathcal N(A)}(B)=h_k$.
Duan previously obtained the same numbers for his alternating chain
links and thereby answered \cite[Conjecture 1.8(3)]{BAFH}
\cite[Remark 6.9]{DuanU}.

For the upper bound let $\mu_i$ be the averaged eigenvalue counting
measure of $\rho_\chi(B)^*\rho_\chi(B)$ divided by $N_i$. All measures
are probabilities on $[0,k^2]$. For $g\in G$, the averaged normalized
trace of $\rho_\chi(g)$ equals the indicator of
$K_i=\ker(D_i\to (D_i)_{\rm ab}/\Tor)$. Indeed, outside $D_i$ the coset
permutation has no fixed point; inside $D_i$ the characters of the
conjugates average to zero unless $g\in K_i$, since $K_i\lhd G$.
As $K_i\subset D_i$ and the latter are nested with trivial intersection,
this trace tends to the coefficient of the identity on every group
ring element. Applying this to the powers of $B^*B$ gives moment,
and hence weak, convergence to its group trace spectral measure $\mu$.
Apply weak convergence to the continuous functions
$\log\max(x,\delta)$ and then decrease $\delta$ to zero. This yields
\[
 \limsup_i\frac{m(\det\rho_\chi(B))}{N_i}
 =\limsup_i\tfrac12\int\log x\,d\mu_i(x)
 \le \tfrac12\int\log x\,d\mu(x)=\log h_k .
\]
On the left the Mahler measure is in the universal character variables.
On the right the operator is injective and its logarithm is integrable
by the cited free group determinant formula. Theorem~\ref{th:alex}
identifies $m(I_D)$ with that finite determinant integral. The lower
bound is Lemma~\ref{le:per} and Proposition~\ref{pr:ind}.
\end{proof}

\section{Torsion supported outside prescribed sets of primes}\label{sec:primes}

For a finite abelian group $T$ and a finite set of primes $\mathcal S$,
write $T_{\mathcal S}$ for the sum of its primary subgroups at those
primes. The closed examples admit a refinement which distinguishes the
primes dividing the covering degree from those supplying torsion.

\begin{theorem}\label{th:escape}
Fix $k\ge5$. There is a single closed fibered hyperbolic manifold
$Y\to X_k$ of degree $v$ with the following property. Given any sequence
of finite sets of primes $\mathcal S_i$, there are nested profinitely
cofinal covers $Y_i$ regular over $Y$ such that, writing
$N_i=[Y_i:Y]$ and $T_i=\Tor H_1(Y_i;\Z)$, one has
\[
 \frac{\log |(T_i)_{\mathcal S_i}|}{N_i}\longrightarrow0,\qquad
 \liminf_i\frac{\log|T_i/(T_i)_{\mathcal S_i}|}{N_i}\ge v c_k .
\]
Alternatively, for any specified prime $p$, the tower may be chosen
with finite $p$-group deck groups, cofinal for the pro-$p$ topology on
$\pi_1Y$ and with trivial intersection, satisfying the same two bounds.
In particular one may take $\mathcal S_i$ to be all primes up to any
prescribed threshold tending to infinity.
\end{theorem}
\begin{proof}
In Corollary~\ref{cor:fiber} choose $V=\pi_1Y$ also inside a compact
special finite-index subgroup of $G$, using virtual specialness and one
more bounded-index intersection \cite{Agol,AFW}. It lies in a
right-angled Artin group and is residually $p$ for every prime $p$:
right-angled Artin groups are residually torsion-free nilpotent, and
finitely generated torsion-free nilpotent groups are residually $p$
\cite{AFW}. Fix a primitive fibration $\phi:V\to\Z$. All fully invariant
finite-index subgroups $D$ of $V$ satisfy
$m(\Delta_D)\ge [V:D] v c_k$.

First fix such a $D$. Divide $\phi|_D$ by its positive divisibility
to obtain $\phi_D$, write $H=\ker\phi_D$, and choose $s\in D$ with
$\phi_D(s)=1$. In the free abelianization write
$\Gamma_D=\Lambda\oplus\Z[s]$ with $\Lambda$ the image of $H$.
Put $b=\operatorname{rank}\Lambda$. The subgroup $D(n)$ of
Lemma~\ref{le:ab} has fiber $H_n=\ker(H\to\Lambda/n\Lambda)$
and time generator $s^n$. Let $B_n$ denote the action of $s$ on
$H_1(H_n;\Z)$, a free abelian group. For an automorphism $A$ of a
finite-dimensional complex vector space put
$J(A)=\sum_\lambda\log\max(1,|\lambda|)$, with algebraic multiplicity.
The following limit is for fixed $D$:
\begin{equation}\label{eq:prime-riemann}
          \frac{J(B_n)}{n^b}\longrightarrow m(\Delta_D).
\end{equation}

Indeed, let $\xi$ be a unitary character of $\Lambda$. In the infinite
$\Lambda$-cover of the fiber, the chosen lift of $s$ commutes with
$\Lambda$. At $\xi$ let $B_{j,\xi}$ be its action on the $j$th
twisted fiber homology group. The mapping-torus cone, with variable $z$
in the time direction, has torsion
$\prod_{j=0}^2\det(1-zB_{j,\xi})^{(-1)^{j+1}}$.
At chain level all determinants of $1-zB$ have constant coefficient
one, so all denominators remain nonzero polynomials at every $\xi$.
The universal Milnor--Turaev formula ($b_1(D)\ge2$) normalizes
$\Delta_D$ as a polynomial in $z$ with constant term one and identifies
all these specializations. For $\xi\ne1$ the zeroth and second twisted
homology groups vanish; for $\xi=1$ their factors $1-z$ have Mahler
measure zero. Hence $h(\xi)=m_z(\Delta_D(\xi,z))=J(B_{1,\xi})$.
This function is continuous: the reciprocal polynomials of fixed
formal degree are monic, and Jensen's formula sums the continuous
function $\log\max(1,|\lambda|)$ over their roots. The finite
$\Lambda/n\Lambda$-cover splits in complex homology into these character
spaces. Thus $J(B_n)/n^b$ is the average of $h$ on the $n$-torsion
grid. Riemann sums and Fubini give \eqref{eq:prime-riemann}, also along
$n=p^a$.

For a fixed $A\in\GL_d(\Z)$ let
$T(h)=\Tor\operatorname{coker}(A^h-I)$. Two one-variable facts are
\begin{equation}\label{eq:local-cyc}
 \lim_{h\to\infty}\frac{\log|T(h)|}{h}=J(A),\qquad
 \log|T(h)_{\{q\}}|=O_{A,q}(\log(h+1))
\end{equation}
for every fixed prime $q$. The first follows directly from
\cite[Theorem 1(A)]{Dimitrov} applied to the module $\Z^d$ with $z$
acting by $A$; its order is $\det(zI-A)$. For the second, split the
rational lattice into the cyclotomic and noncyclotomic primary
subspaces and take their intersection lattices. Their direct sum has
fixed finite index $I$. The kernel and cokernel of the induced map
on cokernels of $A^h-I$ have order bounded by $I$ by the snake lemma.
The image of torsion from the smaller lattice then has index at most
$I$ in the torsion of the larger cokernel: a torsion element lying in the image lifts to a torsion element
because the kernel is finite. The quotient by the full image has order
at most $I$. On the cyclotomic part the entries of
$A^h-I$ grow polynomially in $h$, by Jordan form, so all its minors
are polynomially bounded. The torsion order divides a nonzero minor of
maximal rank (the zero-rank convention gives order one).
On the noncyclotomic part the cokernel has order $|\det(A^h-I)|$.
All eigenvalues are $q$-adic units, since $A$ is integral unimodular.
For any such algebraic unit $\lambda$ which is not a root of unity,
in a finite extension of $\Q_q$ one has
$v_q(\lambda^h-1)\le C_\lambda+v_q(h)$ whenever $\lambda^h\ne1$.
Indeed, first require divisibility of $h$ by the order of its residue,
else the valuation is zero. After removing that order, raising to a
power prime to $q$ does not change the valuation of the difference
from one. For sufficiently large $q$-power exponents the $q$-adic
logarithm is isometric and each further $q$th power increases the
normalized valuation by one. Summing over the eigenvalues proves
\eqref{eq:local-cyc}. Related primary growth in cyclic covers is
studied by Silver and Williams \cite{SWp}.

At step $i$ take a fully invariant $D\le V$ inside the preceding
level and the $i$th term of a neighborhood basis of the identity.
In the profinite case use bounded-index intersections. In the pro-$p$
case use intersections of kernels of all maps to $p$-groups of bounded
order; these have finite $p$-power index and are fully invariant.
Choose $n$ sufficiently large in \eqref{eq:prime-riemann}, a $p$-power
in the latter case. Now take the further subgroup
\[
                 U=D(n)\cap\ker(\phi_D\bmod nh).
\]
It is normal in $V$: $D(n)$ is fully invariant in $V$, and conjugation
by $V$ preserves $\phi_D$ on $D$. Its fiber is $H_n$, its time
generator $s^{nh}$, and its index in $V$ is $[V:D]n^{b+1}h$.
The abelianization exact sequence for the bundle identifies its torsion
with $T(h)$ for $A=B_n^n$. Since $J(B_n^n)=nJ(B_n)$, choose $h$
sufficiently large in \eqref{eq:local-cyc} that the total normalized
logarithm is at least $v c_k-2/i$ and the normalized contribution of
the finite set $\mathcal S_i$ is at most $1/i$. Again $h$ can be a
$p$-power; normality and the index formula then give a $p$-group deck
group. The choice of $D$ ensures nesting and the stated cofinality. The index can be made strictly larger at each step by increasing $h$.
\end{proof}

\section*{Use of generative AI}
ChatGPT was used in developing and checking arguments, searching the
literature, and preparing and revising the \LaTeX{} manuscript.

\end{document}